\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,mathrsfs,booktabs,longtable,array,needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Sharp collision bounds for matrix resolvents via mixed transfer kernels},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathrm M}

\newcommand{\T}{\mathcal T}
\newcommand{\Smap}{\mathcal S}
\newcommand{\CP}{\mathrm{CP}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\vecop}{vec}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Ad}{Ad}
\title[Sharp collision bounds for matrix resolvents]{Sharp collision bounds for matrix resolvents via mixed transfer kernels}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}
\subjclass[2020]{Primary 47A63, 15B48; Secondary 46L07, 47A10, 26B15}
\keywords{completely positive map, matrix words, determinant kernel, resolvent, inverse fibre, Perron normalization}
\begin{document}
\raggedbottom
\allowdisplaybreaks[2]
\begin{abstract}
For two labelled tuples of complex matrices, a mixed transfer operator
encodes the inner products of all ordered trace words. Its determinant
gives a positive kernel and a logarithmic comparison identity with an
explicit sum of squared word discrepancies. Matrix-unit observations
give a finite resolvent formula for the full matrix-word discrepancy;
even and odd word classes satisfy completely positive order bounds.
A balanced block resolvent gives inverse stability on the pair domain
determined by the product of two spectral radii.

We apply these constructions to
$\Phi(X)=X-\sum_jc_j(X-P_j)^{-1}$.
Under faithful Perron normalizations, a positive Gram of simultaneous
intertwining equations gives a sharp lower bound on the product of
the two radii at a collision. When the Hermitian pole differences
generate the full matrix algebra, critical collisions force a
Hermitian-unitary sign grading and are adjoint-reflections.
Explicit noncommuting families attain the bound.
For scalar-pole functional calculus, an independent spectral lift
gives an all-size inverse-volume inequality, an explicit positive
correction, and a sharp threshold for the spectral-density exponent.
The fibre and stability statements make no claim about total inverse
volume for arbitrary matrix pole locations.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section*{Table of results}
\renewcommand{\arraystretch}{1.16}
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.48\textwidth}>{\raggedright\arraybackslash}p{.18\textwidth}@{}}
\toprule
Input or hypotheses&Conclusion&Statement and proof\\\midrule
Stable labelled complex matrix tuples&
A determinant defect controls every nonempty trace word; its kernel has
positive powers of every nonnegative order&
\hyperref[th:kernel]{Theorem \ref*{th:kernel}}\\
Common original carrier&
Marked resolvents control full matrix words, with completely positive
parity and residue-class remainders&
\hyperref[th:marked]{Theorem \ref*{th:marked}}\\
Product of self radii less than one&
Balanced opposite-sign resolvent block and quantitative inverse stability&
\hyperref[th:block]{Theorem \ref*{th:block}}\\
Faithful Perron data&
Collision bound $\rho_X\rho_Z\ge(1-\gamma/2)^{-2}$ and a coercive
two-point estimate&
\hyperref[th:gap]{Theorem \ref*{th:gap}}\\
Hermitian poles with irreducible difference algebra&
Every critical collision is a graded adjoint-reflection&
\hyperref[th:grading]{Theorem \ref*{th:grading}}\\
Explicit Pauli pole family&
The gap bound is attained over an entire parameter interval&
\hyperref[prop:sharp]{Proposition \ref*{prop:sharp}}\\
Positive-residue scalar rational map&
Spectral inverse-volume comparison in every size for $\beta\ge1$;
the threshold is sharp&
\hyperref[th:lift]{Theorem \ref*{th:lift}}\\
The map $x-c/x$&
Principal-minor sum of squares for the Hermitian correction and a
rank-two commutator relation&
\hyperref[th:correction]{Theorem \ref*{th:correction}}\\
\bottomrule
\end{longtable}
\normalsize
\clearpage

\section{Introduction}
The separate spectra of several matrices do not determine their ordered
products. Likewise, traces of all products need not recover a tuple:
strictly upper triangular matrices can be invisible to every nonempty
trace word. A useful comparison therefore has to specify both the
construction language and its observations.

The basic object here is
\begin{equation}\label{eq:mixed}
 \T_{A,B}(H)=\sum_{j=1}^r A_jHB_j^*,\qquad
 T_{A,B}=\sum_{j=1}^r\overline{B_j}\otimes A_j.
\end{equation}
The second expression is the matrix of the first in column-stacking
coordinates. If $A_j\in\M_n(\C)$ and $B_j\in\M_m(\C)$, then $H$ is
$n$ by $m$. We write $\Smap_A=\T_{A,A}$.
For a word $w=j_1\cdots j_k$, put $A_w=A_{j_1}\cdots A_{j_k}$.

Two consequences explain the scope of this object. Its powers retain
every ordered trace comparison:
\[
 \Tr(T_{A,B}^k)=\sum_{|w|=k}\Tr(A_w)\overline{\Tr(B_w)}.
\]
For a nonlinear resolvent map, the same mixed operator is its exact
two-point divided difference. This connects word comparison to inverse
stability and collision geometry.

Completely positive kernels and noncommutative reproducing kernel
Hilbert spaces have an established theory; see
Ball--Marx--Vinnikov \cite{BMV}. We use that positive-kernel mechanism
explicitly, keeping the finite transfer realization and the distinction
between trace and marked observations. The faithful normalizations
used for critical fibres belong to the Perron--Frobenius theory of
positive maps \cite{EHK}. The scalar inverse-branch identity in the
last section is classical and is related to the hyperplane-arrangement
identity of Aomoto--Forrester \cite{AF}. All arguments needed for the
statements below are given here, except for the standard existence of
faithful Perron eigenmatrices for irreducible finite-dimensional
completely positive maps.

Throughout, positive means positive semidefinite, while $P>0$ means
positive definite. Spectral radius is denoted by $\rho$.
For a matrix $H$, $|H|=(H^*H)^{1/2}$.
Completely positive order, $\mathcal U\preceq_{\CP}\mathcal V$, means
that $\mathcal V-\mathcal U$ is completely positive.

\section{Block positivity and the spectral domain}
\begin{lemma}[Block Cauchy--Schwarz]\label{lem:cs}
For square complex matrices $H,N$ and $k\ge0$,
\begin{equation}\label{eq:cs}
 |\Tr(N^*\T_{A,B}^k(H))|^2
 \le \Tr(|N^*|\Smap_A^k(|H^*|))
       \Tr(|N|\Smap_B^k(|H|)).
\end{equation}
In particular, for Schatten induced norms,
\[
 \norm{\T_{A,B}^k}_{p\to q}^2
 \le \norm{\Smap_A^k}_{p\to q}\norm{\Smap_B^k}_{p\to q},
 \qquad 1\le p,q\le\infty,
\]
and
\begin{equation}\label{eq:radius}
 \rho(T_{A,B})^2\le\rho(T_{A,A})\rho(T_{B,B}).
\end{equation}
The spectral-radius assertion also holds for different carrier dimensions.
\end{lemma}
\begin{proof}
Polar decomposition shows that
\[
 \begin{pmatrix}|H^*|&H\\H^*&|H|\end{pmatrix}\succeq0.
\]
Apply $k$ times the completely positive map with Kraus matrices
$\diag(A_j,B_j)$. Pair the result in trace with the positive matrix
\[
 \begin{pmatrix}a|N^*|&-e^{i\theta}N\\
 -e^{-i\theta}N^*&a^{-1}|N|\end{pmatrix},
 \qquad a>0.
\]
Its positivity follows from the same polar-decomposition factorization.
The nonnegative trace is $a u+a^{-1}v-2\Rea(e^{-i\theta}z)$, where
$u,v$ are the two diagonal traces in \eqref{eq:cs} and
$z=\Tr(N^*\T_{A,B}^k(H))$. Optimization gives $|z|^2\le uv$,
including the cases $u=0$ or $v=0$ by a limit.
Schatten duality proves the norm inequality. Taking $p=q=2$,
$k$th roots and using Gelfand's formula proves \eqref{eq:radius}.
For rectangular carriers one can instead apply the operator
Cauchy--Schwarz inequality to
$\sum_{|w|=k}A_wHB_w^*$:
\[
 \norm{\T_{A,B}^k(H)}
 \le \norm{\Smap_A^k(I)}^{1/2}
      \norm{\Smap_B^k(I)}^{1/2}\norm{H}.
\]
Taking $k$th roots again gives the result.
\end{proof}

A useful domain for a fixed $t>0$ is
\[
 \mathcal D_t=\{A:t\rho(T_{A,A})<1\}.
\]
Lemma \ref{lem:cs} makes every cross logarithm between two elements
of this domain convergent. The self determinants
$\det(I-tT_{A,A})$ are positive real: $\Smap_A$ preserves Hermitian
matrices, its characteristic polynomial is real, and this determinant
has no zero on the interval from $0$ to $t$.

\begin{theorem}[Balanced opposite-sign resolvent]\label{th:block}
Let $r_A=\rho(\Smap_A)$ and $r_B=\rho(\Smap_B)$ satisfy $r_Ar_B<1$.
Choose $\lambda>0$ with $\lambda r_A<1$ and
$\lambda^{-1}r_B<1$. For every square matrix $R$, put
$H=(I+\T_{A,B})^{-1}R$. Then
\begin{equation}\label{eq:block}
 \begin{pmatrix}
 (I-\lambda\Smap_A)^{-1}(|R^*|)&H\\
 H^*&(I-\lambda^{-1}\Smap_B)^{-1}(|R|)
 \end{pmatrix}\succeq0.
\end{equation}
The assertion holds at every ancillary matrix level.
More generally, the same construction controls
$(I-z\T_{A,B})^{-1}$ whenever $|z|^2r_Ar_B<1$.
\end{theorem}
\begin{proof}
Use the CP map with Kraus matrices
$\diag(\sqrt\lambda A_j,-B_j/\sqrt\lambda)$.
Its four corner operators are $\lambda\Smap_A$,
$\lambda^{-1}\Smap_B$, $-\T_{A,B}$ and $-\T_{B,A}$.
Their spectral radii are less than one by
Lemma \ref{lem:cs}. Summing its powers on the positive block of $R$
gives \eqref{eq:block}. Every summand is CP, so the argument
survives amplification. For $z=|z|e^{i\theta}$ use
$\diag(\sqrt{|z|\lambda}A_j,e^{-i\theta}
\sqrt{|z|/\lambda}B_j)$, and choose
$|z|\lambda r_A<1$, $|z|\lambda^{-1}r_B<1$.
\end{proof}

\section{A determinant kernel for all trace words}
\begin{theorem}\label{th:kernel}
For $A,B\in\mathcal D_t$ define
\[
 d_t(A,B)^2=
 \log\frac{|\det(I-tT_{A,B})|^2}
 {\det(I-tT_{A,A})\det(I-tT_{B,B})}.
\]
Then
\begin{equation}\label{eq:distance}
 d_t(A,B)^2=\sum_{k\ge1}\frac{t^k}{k}
       \sum_{|w|=k}|\Tr(A_w)-\Tr(B_w)|^2.
\end{equation}
Consequently
\[
 |\det(I-tT_{A,B})|^2
 \ge\det(I-tT_{A,A})\det(I-tT_{B,B}).
\]
The function $d_t$ is a Hilbert pseudometric, invariant under independent
similarities. The kernel
\[
 H_t(A,B)=-\Log\det(I-tT_{A,B})
\]
is positive semidefinite, and so is $\exp(\alpha H_t(A,B))$ for every
$\alpha\ge0$. Here $\Log$ is normalized to vanish at $t=0$.
\end{theorem}
\begin{proof}
Expansion of the power of the Kronecker sum in \eqref{eq:mixed} gives
the trace-word identity in the introduction. The convergent series
\[
 -\Log\det(I-tT)=\sum_{k\ge1}\frac{t^k}{k}\Tr(T^k)
\]
therefore identifies $H_t$ with the Gram kernel of the vector
$(\sqrt{t^{|w|}/|w|}\Tr(A_w))_{w\ne\varnothing}$.
Subtracting twice the real cross inner product from the two squared
norms gives \eqref{eq:distance}. Similarities preserve every trace word.
The exponential is positive because each Schur power of a positive
Gram matrix is positive and the exponential series has nonnegative
coefficients. Convergence follows from the diagonal bounds.
\end{proof}

The associated real kernel
\[
 k_{t,\alpha}(A,B)=\exp\bigl(-\alpha d_t(A,B)^2/2\bigr),
 \qquad\alpha\ge0,
\]
is positive semidefinite and has unit diagonal. Indeed, regard the
trace-word feature space as a real Hilbert space. The usual
factorization of this expression into two positive diagonal factors
and the exponential of its real inner product proves positivity
by the same Schur-power argument. This is the Gaussian-kernel
consequence of the feature identity.

\begin{corollary}[Cyclic witnesses]\label{cor:word}
If a word $w$ of length $k$ is a $p$fold repetition of a primitive
cyclic word, then
\[
 |\Tr(A_w)-\Tr(B_w)|\le \sqrt p\,t^{-k/2}d_t(A,B).
\]
The constant $\sqrt p$ is sharp as a universal constant.
\end{corollary}
\begin{proof}
The cyclic orbit has $k/p$ distinct words with the same trace.
Their contribution to \eqref{eq:distance} is
$t^k|\Tr(A_w)-\Tr(B_w)|^2/p$.
For sharpness compare a $p$-cycle permutation matrix with the zero
matrix of the same size. The first nonzero trace is at length $p$,
and the squared distance is $-p\log(1-t^p)$. Let $t\downarrow0$.
\end{proof}

\begin{proposition}[Finite equality and arithmetic separation]\label{prop:finite}
Equality in Theorem \ref{th:kernel} means agreement of all nonempty
trace words. If there is a discrepancy, one occurs at length at most
$L=n^2+m^2$. For integer tuples and $0<t\le1$ in the stability domain,
a nonzero discrepancy implies $d_t(A,B)^2\ge t^L/L$.
\end{proposition}
\begin{proof}
Represent a word by right multiplication on
$\M_n\oplus\M_m$, with initial state $(I,I)$ and output
$(X,Y)\mapsto\Tr X-\Tr Y$. To exclude the empty word, start from
the states $(A_j,B_j)$ after one letter. Successive reachable spaces
either grow or have already stabilized under every generator.
A nonzero output is therefore detected within $L$ letters.
For integer tuples it has absolute value at least one. The function
$t^k/k$ decreases with positive integer $k$ when $t\le1$,
so \eqref{eq:distance} proves the bound.
\end{proof}

\begin{remark}
Trace equality does not identify a marked representation. For example,
a strictly upper triangular tuple and zero have the same nonempty
trace words. The next section retains the matrix observations.
\end{remark}

For normalized traces $\tau_n=\Tr/n$, the same construction gives
\[
 \widehat d_t^2=
 -\frac{\log\det(I-tT_{A,A})}{n^2}
 -\frac{\log\det(I-tT_{B,B})}{m^2}
 +\frac{2\Rea\Log\det(I-tT_{A,B})}{nm}.
\]
Two compatibility laws are immediate from its feature vector.
A common contractive linear mixing of the labelled generators
contracts $\widehat d_t$, because at length $k$ it acts by the
$k$fold tensor power of the mixing matrix.
If $C$ is a common tuple of contractions, synchronized tensor products
satisfy
\[
 \widehat d_t(A\otimes C,B\otimes C)\le\widehat d_t(A,B).
\]
Indeed $\tau(A_w\otimes C_w)=\tau(A_w)\tau(C_w)$ and
$|\tau(C_w)|\le1$. The stability domain persists: for positive
inputs the tensor-word sums are bounded using
$C_wC_w^*\preceq I$. These statements concern the displayed
operations, rather than arbitrary substitutions of words.

\section{Marked resolvents and complete-order remainders}
All tuples in this section act on the same identified carrier $\C^n$.
Write $D_w=A_w-B_w$ and, on the common convergence disk, define
\[
 \Delta_z(X)=\sum_{k\ge0}z^k\sum_{|w|=k}D_wXD_w^*,\qquad
 \mathcal L_z(X)=\sum_{k\ge1}\frac{z^k}{k}
                            \sum_{|w|=k}D_wXD_w^*.
\]
The empty-word discrepancy vanishes.
\begin{theorem}\label{th:marked}
For $t>0$ in the common stability domain,
\begin{equation}\label{eq:cporder}
 -\mathcal L_t\preceq_{\CP}\mathcal L_{-t}
 \preceq_{\CP}\mathcal L_t\preceq_{\CP}\Delta_t,\qquad
 -\Delta_t\preceq_{\CP}\Delta_{-t}\preceq_{\CP}\Delta_t.
\end{equation}
Let $v=\vecop(I_n)$ and
\[
 R_t(A,B)=v^*(I-tT_{A,B})^{-1}v.
\]
Then
\begin{equation}\label{eq:energy}
 E_t(A,B):=R_t(A,A)+R_t(B,B)-2\Rea R_t(A,B)
 =\sum_{k\ge0}t^k\sum_{|w|=k}\norm{D_w}_F^2.
\end{equation}
In particular $\norm{D_w}_F\le t^{-|w|/2}\sqrt{E_t}$.
The full discrepancy map is
\[
 \Delta_t=(I-t\T_{A,A})^{-1}+(I-t\T_{B,B})^{-1}
 -(I-t\T_{A,B})^{-1}-(I-t\T_{B,A})^{-1}.
\]
\end{theorem}
\begin{proof}
Expand each resolvent. The four terms at a fixed word combine into
$D_wXD_w^*$. Taking its trace at $X=I$ gives \eqref{eq:energy}.
For \eqref{eq:cporder}, the differences
$\mathcal L_t\pm\mathcal L_{-t}$ are twice the even and odd
word Kraus sums. Also $\Delta_t-\mathcal L_t$ has coefficients
$(1-1/k)t^k\ge0$. The other bounds are identical without the factor $1/k$.
Every assertion is at the level of CP maps, so it survives every
ancillary amplification.
\end{proof}

The same argument gives a full disk of comparisons. For $|z|\le t$,
the block map with diagonal corners $\Delta_t$ and cross corners
$\Delta_z,\Delta_{\bar z}$ is CP. At a word of length $k$, its scalar
coefficient matrix is
$\left(\begin{smallmatrix}1&(z/t)^k\\(\bar z/t)^k&1\end{smallmatrix}\right)$.
Fourier projection selects any length residue class as a CP submap.
Selecting a regular language of words also gives a CP submap:
a deterministic finite automaton retains its initial state, accepting
states and letter transitions; the corresponding direct-sum transfer
operator has the required accepted-word resolvent. Positivity follows
termwise and the selected sum is dominated by the full CP sum.

The marking has a direct determinant interpretation. Adjoin the same
letters $\sqrt\epsilon E_{ij}$ to both tuples. Their mixed transfer is
$\epsilon vv^*$, and the determinant lemma gives
\[
 \det(I-tT_{A,B}-t\epsilon vv^*)
 =\det(I-tT_{A,B})(1-t\epsilon R_t(A,B)).
\]
The coefficient of $\epsilon$ in the marked squared determinant
distance is $tE_t(A,B)$. One matrix-unit mark closes every matrix
entry of every word into a trace.

If $J$ is the Choi matrix, $d_t^2=v^*J(\mathcal L_t)v$ and
$\Tr J(\mathcal L_t)=\int_0^t E_s\,ds/s$. Thus
\[
 |d_{-t}^2|\le d_t^2
 \le n\int_0^t E_s\,\frac{ds}{s}\le nE_t.
\]
Here $d_{-t}^2$ denotes the real logarithmic defect at $-t$,
which can be negative. The factor $n=\norm v^2$ arises only after
taking this scalar observation. The CP-order statement is stronger.

\section{Matrix resolvents and inverse stability}
Fix $c_j>0$ and matrices $P_j$, and define
\begin{equation}\label{eq:phi}
 \Phi(X)=X-\sum_jc_j(X-P_j)^{-1}
\end{equation}
away from all poles. Put $A_j(X)=\sqrt{c_j}(X-P_j)^{-1}$ and
$r_X=\rho(\Smap_{A(X)})$.
\begin{proposition}\label{prop:fibre}
For arbitrary complex $X,Z$ in the domain, set $B_j(Z)=A_j(Z)^*$.
Then
\[
 \Phi(X)-\Phi(Z)=(I+\T_{A(X),B(Z)})(X-Z).
\]
Distinct points in one fibre satisfy $r_Xr_Z\ge1$.
Consequently $\{X:r_X<1\}$ is globally injective.
For $H=X-Z$ in a common fibre,
\[
 \norm H_F^4\le
 \Tr(|H^*|\Smap_{A(X)}(|H^*|))
 \Tr(|H|\Smap_{A(Z)}(|H|)).
\]
\end{proposition}
\begin{proof}
The resolvent identity gives
\[
 (X-P)^{-1}-(Z-P)^{-1}
 =-(X-P)^{-1}(X-Z)(Z-P)^{-1}.
\]
This proves the mixed equation with the stated adjoint.
At a collision $-1$ is a mixed eigenvalue.
Since $\Smap_{B(Z)}=\Smap_{A(Z)}^*$, Lemma \ref{lem:cs}
gives the radius bound. Apply \eqref{eq:cs} with $N=M=H$ and $k=1$
for the last inequality. For Hermitian $Q$,
$\Tr(Q\Smap_{A(Z)}^*(Q))=\Tr(Q\Smap_{A(Z)}(Q))$,
which explains the second factor.
\end{proof}

Theorem \ref{th:block}, with residual $\Phi(X)-\Phi(Z)$, supplies
quantitative inverse control whenever $r_Xr_Z<1$.
No commutativity is needed. The diagonal Jacobian requires a separate
distinction. For arbitrary complex $X$ the holomorphic derivative is
$I+\T_{A(X),A(X)^*}$.
For Hermitian $X$ and Hermitian poles it is $I+\Smap_{A(X)}$
on the real Hermitian space. In the subcritical region,
\[
 \det(I-\Smap_{A(X)})
 \le|\det_{\C}D\Phi(X)|
 \le\det(I-\Smap_{A(X)})^{-1}.
\]
To see the general bound, expand the logarithm and use
$|\Tr(T_{A,A^*}^k)|\le\Tr(T_{A,A}^k)$ from trace-word
Cauchy--Schwarz. On the Hermitian slice the determinant is positive.
On the full complex space considered as real, the Jacobian is the
squared modulus.

\section{A coupled collision gap and critical pole symmetry}
We now retain positive frames. Suppose
$\Smap_A(P)=r_AP$, $\Smap_B(Q)=r_BQ$ with $P,Q>0$ and $r_A,r_B>0$.
Set
\[
 \alpha_j=r_A^{-1/2}P^{-1/2}A_jP^{1/2},\qquad
 \beta_j=r_B^{-1/2}Q^{-1/2}B_jQ^{1/2}.
\]
Both tuples are unital. Assume a faithful invariant state
$\sigma>0$ satisfies $\sum_j\alpha_j^*\sigma\alpha_j=\sigma$.
These hypotheses hold for irreducible finite CP maps \cite{EHK};
they are not assigned to arbitrary reducible sources.
Use
\[
 \langle K,L\rangle_\sigma=\Tr(\sigma KL^*),\qquad
 \gamma=\min_{K\ne0}
 \frac{\sum_j\norm{\sigma^{1/2}(\alpha_jK+K\beta_j)}_F^2}
      {\norm{\sigma^{1/2}K}_F^2}.
\]
This is the smallest generalized eigenvalue of a finite positive Gram.

\begin{theorem}[Collision and residual gap]\label{th:gap}
Apply these normalizations to
$A=A(X)$ and $B=A(Z)^*$. Write
\[
 q=\sqrt{r_Xr_Z},\quad K=P^{-1/2}(X-Z)Q^{-1/2},\quad
 F=P^{-1/2}(\Phi(X)-\Phi(Z))Q^{-1/2}.
\]
Then
\begin{equation}\label{eq:coercive}
 \Rea\langle F,K\rangle_\sigma
 \ge (1-q+q\gamma/2)\norm K_\sigma^2.
\end{equation}
If the coefficient is positive, it is a lower bound for
$\norm F_\sigma/\norm K_\sigma$.
A nonzero collision requires $\gamma<2$ and
\begin{equation}\label{eq:gap}
 r_Xr_Z\ge(1-\gamma/2)^{-2}.
\end{equation}
\end{theorem}
\begin{proof}
The mixed equation becomes
$\T_{\alpha,\beta}(K)=(F-K)/q$.
Unitality and stationarity give
\begin{align*}
 \sum_j\norm{\sigma^{1/2}(\alpha_jK+K\beta_j)}_F^2
 &=2\norm K_\sigma^2+
          2\Rea\langle\T_{\alpha,\beta}(K),K\rangle_\sigma\\
 &=2(1-q^{-1})\norm K_\sigma^2+
          2q^{-1}\Rea\langle F,K\rangle_\sigma.
\end{align*}
The definition of $\gamma$ proves \eqref{eq:coercive}.
For a collision $F=0$, this identity says
$\gamma\le2(1-q^{-1})<2$ and gives \eqref{eq:gap}.
\end{proof}

\begin{theorem}[Critical adjoint-reflections]\label{th:grading}
Suppose the active poles are Hermitian, $n>1$, and the unital algebra
generated by $P_j-P_1$ is $\M_n(\C)$.
If $X\ne Z$, $\Phi(X)=\Phi(Z)$ and $r_Xr_Z=1$, then
$r_X=r_Z=1$. There is a Hermitian unitary involution $U$, unique up to sign,
such that
\begin{equation}\label{eq:grade}
 U(P_j-P_1)U=-(P_j-P_1),\qquad
 Z=P_1-U(X-P_1)^*U.
\end{equation}
The common target is fixed by the same adjoint-reflection.
If the pole differences have no sign self-intertwiner, every distinct
fibre pair has $r_Xr_Z>1$.
\end{theorem}
\begin{proof}
The algebra generated by the resolvents contains their inverses by
Cayley--Hamilton, and hence every pole difference. Thus both required
CP maps are irreducible and have faithful Perron data.

At $q=1$, the sum of squares in the proof of Theorem \ref{th:gap}
vanishes. Hence $\alpha_jK=-K\beta_j$ for every $j$ and
$\Smap_\alpha(KK^*)=KK^*$. A positive fixed matrix of an
irreducible unital map is scalar. Indeed its top eigenspace is
invariant under every adjoint Kraus operator, by applying the fixed
equation to the positive matrix $\lambda_{\max}I-KK^*$.
Irreducibility forces that eigenspace to be the whole space.
Thus $K$ is invertible.

Undo the positive frames. An invertible $S$ satisfies
$A_j(X)S=-r_X S A_j(Z)^*$, since $r_Z=r_X^{-1}$.
Taking inverses and subtracting the relations for two poles gives
\[
 (P_j-P_k)S=-r_X^{-1}S(P_j-P_k).
\]
A nonzero Hermitian pole difference exists. Similarity preserves
its finite spectrum, so comparison of its largest absolute eigenvalue
forces $r_X=1$, and then $r_Z=1$.
Every difference therefore anticommutes with $S$.
It follows that $S^*S$ and $S^2$ commute with the full difference
algebra, so both are scalar. Normalization and a phase choice give a
Hermitian unitary involution $U$; any two such intertwiners differ by
a scalar, which proves uniqueness up to sign.
The original inverse relation gives the second equation in
\eqref{eq:grade}.

Define $\mathcal R(X)=P_1-U(X-P_1)^*U$.
Equation \eqref{eq:grade} implies
$(\mathcal R(X)-P_j)^{-1}=-U(X-P_j)^{-*}U$.
Thus $\Phi\mathcal R=\mathcal R\Phi$, and a common target is fixed.
The final assertion follows from the necessary intertwiner.
\end{proof}
Conversely, a point $X$ with $r_X=1$, a distinct reflected point,
and a reflection-fixed target gives a critical collision.
Existence of the grading alone does not imply existence of such a point.

\section{Attaining families and information lost by scalar observations}
Let $\sigma_1,\sigma_2,\sigma_3$ be the Pauli matrices:
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \sigma_2=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Poles $0,\sigma_1,\sigma_3$, with all weights $1/2$,
have the critical inverse pair $X=\sigma_2$, $Z=-\sigma_2$
over $(\sigma_1+\sigma_3)/4$. Direct inversion gives unital self maps,
so both radii are one. Their pole differences generate $\M_2(\C)$,
and $U=\sigma_2$ is the grading in Theorem \ref{th:grading}.

\begin{proposition}[A sharp noncommuting deformation]\label{prop:sharp}
Take poles $\sigma_1,\sigma_3,\sigma_2,-\sigma_2$ and weights
\[
 (w,w,\eta,\eta),\qquad
 w=\frac52-\frac53\eta,\qquad0\le\eta\le\frac32.
\]
Zero-weight poles are omitted. The points $X=2\sigma_2$,
$Z=-2\sigma_2$ have common target
$(1/2-\eta/3)(\sigma_1+\sigma_3)$.
Their self radii are $r=1+4\eta/9$, and their exact gap is
\[
 \gamma=\frac{8\eta}{9+4\eta}.
\]
Equality holds in \eqref{eq:gap} throughout the interval.
\end{proposition}
\begin{proof}
The two resolvent lists are
\[
 \left(\frac{2\sigma_2-\sigma_1}{5},
       \frac{2\sigma_2-\sigma_3}{5},\sigma_2,\frac{\sigma_2}{3}\right),
\quad
 \left(\frac{-2\sigma_2-\sigma_1}{5},
       \frac{-2\sigma_2-\sigma_3}{5},-\frac{\sigma_2}{3},-\sigma_2\right).
\]
Substitution proves the common target and
$\Smap_X(I)=\Smap_Z(I)=rI$.
The maps are CP and self-adjoint in Hilbert--Schmidt inner product,
so $r$ is their spectral radius. Their normalized invariant state
is $I/2$.

Let $T$ be the unnormalized mixed transfer. The displayed matrices
give $T\vecop(\sigma_2)=-\vecop(\sigma_2)$.
Also $T$ is Hermitian and affine in $\eta$.
At $\eta=0$, the two self maps are unital; Lemma \ref{lem:cs}
gives $\norm T\le1$. At $\eta=3/2$, $T=-\Ad_{\sigma_2}$,
whose eigenvalues are $\pm1$. Thus $T+I\succeq0$ at both
endpoints and throughout the interval.
Its least eigenvalue is exactly $-1$.
The joint Gram in the normalized frame is $2I+2T/r$,
so its least eigenvalue is $2-2/r$, as stated.
\end{proof}

The scalar marked energy still loses positioning. For
\[
 N=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 V=\frac15\begin{pmatrix}3&4\\-4&3\end{pmatrix},\quad K=VNV^T,
\]
both squares vanish and both Frobenius norms equal one.
Hence $E_t(N,0)=E_t(K,0)=t$, but
\[
 \sum_S\det(N_{SS})^2=1,\qquad
 \sum_S\det(K_{SS})^2=\frac{913}{625}.
\]
The complete Choi maps differ. With the fixed companion
$D=\diag(-1,1)$, $\Tr(DN)=0$ while $\Tr(DK)=-24/25$.
The observation map is therefore part of the comparison data.

\section{Scalar inverse branches and their spectral lift}
This section concerns scalar functional calculus, including fixed
translations and compositions of that calculus. It makes no assertion
about sums of resolvents at arbitrary matrix pole locations.

Let
\[
 r(x)=ax+b-\sum_{j=1}^m\frac{c_j}{x-d_j},
 \qquad a>0,\quad c_j>0,\quad d_1<\cdots<d_m.
\]
Each interval cut out by the poles maps increasingly onto $\R$.
For each $y$, write $x_j(y)$ for the inverse points and
$w_j(y)=1/r'(x_j(y))$.

\begin{lemma}\label{lem:boole}
The weights satisfy $\sum_jw_j(y)=1/a$. Moreover
$p_k(y)=\sum_jaw_j(y)x_j(y)^k$ is a polynomial of degree $k$
with leading coefficient $a^{-k}$.
\end{lemma}
\begin{proof}
Put $P(z)=\prod_j(z-d_j)$ and
$Q_y(z)=(az+b-y)P(z)-\sum_jc_jP(z)/(z-d_j)$.
All its roots are simple and real, one in each pole interval. Partial
fractions give
\[
 \frac{P(z)}{Q_y(z)}=\sum_j\frac{w_j(y)}{z-x_j(y)}.
\]
Expand $a/(r(z)-y)$ at infinity. The coefficient of $z^{-k-1}$
is a polynomial in $y$ of degree $k$. Its highest term comes from
$k$ factors of $(y-b)/(az)$ and is $a^{-k}y^k$.
The case $k=0$ proves the weight identity.
\end{proof}

Write $\Delta(y)=\prod_{i<j}(y_j-y_i)$ and $N=n(n-1)/2$.
\begin{theorem}[Spectral lift and threshold]\label{th:lift}
For distinct $y_1,\ldots,y_n$ and every $\beta\ge1$,
\begin{equation}\label{eq:lift}
 \sum_{j_1,\ldots,j_n}\prod_iw_{j_i}(y_i)
 \left|\frac{\Delta(x_{j_1}(y_1),\ldots,x_{j_n}(y_n))}
 {\Delta(y)}\right|^\beta
 \ge a^{-n-\beta N}.
\end{equation}
For real symmetric and complex Hermitian functional calculus, respectively
$\beta=1,2$, this is the inverse-Jacobian bound
$\sum_{r(X)=Y}|\det Dr(X)|^{-1}\ge a^{-D}$,
where $D=n+\beta N$ is the real dimension. Consequently, for every
nonnegative measurable $f$,
\[
 \int f(r(X))\,dX\ge a^{-D}\int f(Y)\,dY.
\]
The same inverse-Jacobian and integral conclusions hold for quaternionic
self-adjoint matrices with $\beta=4$ and $D=2n^2-n$.
The constant is sharp. For every $0<\beta<1$, a uniform version
of \eqref{eq:lift} fails already at $n=2$.
\end{theorem}
\begin{proof}
Choose independent $X_i$ on the inverse fibres with probabilities
$aw_j(y_i)$. Multilinearity and Lemma \ref{lem:boole} give
\[
 \mathbb E\Delta(X)=\det[p_{j-1}(y_i)]_{i,j=1}^n
                  =a^{-N}\Delta(y).
\]
Jensen's inequality for $|u|^\beta$ proves \eqref{eq:lift}.
At a simple-spectrum target every inverse matrix commutes with that
target and is obtained by choosing one scalar inverse per eigenvalue.
The derivative acts on diagonal directions by $r'(x_i)$ and on each
off-diagonal real coordinate by $(y_i-y_j)/(x_i-x_j)$.
The latter has multiplicity $\beta$. This proves the Jacobian
formula. The area formula proves the integral statement; pole sets
and repeated-spectrum targets have measure zero.
Affine $r$ gives equality and proves sharpness of the constant.

For the threshold use $r(x)=x-1/x$, targets $(-A,A)$,
$A=s-s^{-1}$ with $s>1$, and $u=s^{-2}$. Direct substitution of the
two branch probabilities gives the left side of \eqref{eq:lift} as
\[
 J_\beta(u)=
 \frac{2^{1-\beta}u+(1+u^{\beta+2})(1-u)^{-\beta}}{(1+u)^2}.
\]
For fixed $0<\beta<1$ this is
$1+(\beta-2+2^{1-\beta})u+O(u^2)$.
The coefficient is strictly negative: it is a strictly convex
function of $\beta$ with zeros at $0$ and $1$.
Small positive $u$ gives the failure.
\end{proof}

\begin{theorem}[Positive correction and the companion pair]\label{th:correction}
For $r(x)=x-c/x$, $c>0$, let
$p_0=1$, $p_1=y$, $p_k=yp_{k-1}+cp_{k-2}$.
Set $P_{ij}=p_{j-1}(y_i)$, let $N$ have ones immediately above
the diagonal, and let $K=PNP^{-1}$. Then the complex-Hermitian
inverse-Jacobian sum is
\begin{equation}\label{eq:minor}
 J_2(y)=\sum_{S\subseteq[n]}c^{|S|}\det(K_{SS})^2.
\end{equation}
In particular, for $n\ge2$,
\[
 J_2(y)\ge1+c^{n-1}\sum_i
 \frac{1}{\prod_{j\ne i}(y_i-y_j)^2}>1.
\]
The bound is an equality when $n=2$.
For $n\ge2$ and $D=\diag(y_i)$ the commutator $[D,K]$ has rank two and
satisfies $[D,K]^3=[D,K]$.
\end{theorem}
\begin{proof}
The scalar two-point law satisfies $X^2=yX+c$,
$\mathbb EX=y$, and $\mathbb E(X-y)^2=c$.
The products $\prod_{i\in S}(X_i-y_i)/\sqrt c$ form an orthonormal
basis of the product-law space. Moreover
$\mathbb E((X-y)X^k)/c=p_{k-1}(y)$, with $p_{-1}=0$.
Parseval therefore gives
\[
 \mathbb E\Delta(X)^2=\sum_Sc^{|S|}A_S^2,
\]
where $A_S$ replaces row $i$ of $P$ by
$(0,p_0(y_i),\ldots,p_{n-2}(y_i))$ exactly when $i\in S$.
Since $\det P=\Delta(y)$, row replacement gives
$A_S/\Delta(y)=\det K_{SS}$. This proves \eqref{eq:minor}.
For $|S|=n-1$, expansion along the first column gives, up to sign,
the Vandermonde with the remaining index omitted. Keeping these
squares proves the lower bound.

In the polynomial basis $p_0,\ldots,p_{n-1}$, multiplication modulo
$\prod_i(x-y_i)$ has the form $M=L-cN+v e_{n-1}^T$,
where $L$ has ones immediately below the diagonal.
Hence
\[
 [M,N]=-e_0e_0^T+(e_{n-1}-Nv)e_{n-1}^T.
\]
Its first diagonal entry is $-1$, its last is $1$, and all other
nonzero entries are in the last column. Direct multiplication
gives the cubic relation and rank two. Conjugation by $P$ transfers
it to $[D,K]$.
\end{proof}

Two further comparisons retain the same scalar inverse-branch law:
\[
 J_2(y)\le\det(I+cKK^T),\qquad
 J_\beta(y)\ge J_2(y)^{\beta/2}\quad(\beta\ge2).
\]
For the first, Cauchy--Binet expands the determinant as the sum of
$c^k$ times the squares of all $k$ by $k$ minors of $K$; keeping
the principal minors gives \eqref{eq:minor}. For the second,
$J_\beta=\mathbb E|\Delta(X)/\Delta(y)|^\beta$ and monotonicity
of probability-space $L^p$ norms applies. At $n=2$ the exact value is
$J_2=1+2c/(y_1-y_2)^2$.

For $a=1$, the measure domination in Theorem \ref{th:lift}
survives compositions and Cartesian products. It also survives fixed
matrix translations and unitary or orthogonal conjugations.
Thus one may compose these maps about different, noncommuting
matrix centres. This closure statement does not replace a composition
by a simultaneous sum of matrix-pole resolvents.

\section{A remaining quantitative question}
The critical theorem is a pointwise statement, and the pole domain is
unbounded. It does not automatically provide a positive uniform gap.
\begin{question}
Fix positive weights and Hermitian poles whose differences generate
$\M_n(\C)$ and admit no sign self-intertwiner. Characterize when
\[
 \inf_{\substack{X\ne Z\\\Phi(X)=\Phi(Z)}}
       \bigl(r_Xr_Z-1\bigr)>0,
\]
with the infimum taken over all complex domain points and understood
as $+\infty$ if there is no collision.
\end{question}
Proposition \ref{prop:fibre} and Theorem \ref{th:grading} make every displayed
term positive. The obstacle is a sequence of fibres approaching a
singular or unbounded degeneration. Any uniform estimate must retain
the corresponding positive frames and possible invariant supports.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}